\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,pdfauthor={Nazeeh Abdul-Hadi},
pdftitle={Complementary correlations near a pure marginal}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\id}{\mathbf1}

\newcommand{\C}{\mathbb C}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\at}{\operatorname{arctanh}}
\newcommand{\pr}[1]{|#1\rangle\langle #1|}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\KL}{D}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\mathrm d}
\newcommand{\nn}{\nonumber}
\newcommand{\sig}{\boldsymbol{\sigma}}
\newcommand{\trho}{\rho_{AB}}
\title[Complementary correlations near a pure marginal]{Complementary correlations near a pure marginal}
\author{Nazeeh Abdul-Hadi}
\date{December 2026}

\begin{document}
\begin{abstract}
For two complementary qubit observables and arbitrary finite
measurements on the other system, we bound the gap between
quantum mutual information and the sum of measured
mutual informations.
Let $q$ be Alice's smaller eigenvalue, $d$ the mass outside
Bob's leading eigenvector and $e$ the mass outside the two
leading joint eigenvectors. For $d>0$ the quantum minus classical
gap in bits is at least $(d-e)\log_2^+(q/d)-d\log_2 6$.
A qubit and a qutrit suffice for sharpness of the leading term.
For fixed positive $q$ the gap equals $h_2(d)-h_2(e)+O_q(d)$
uniformly in Bob's dimension. At joint rank two the gap is
positive if $0<d\le 3q/10$. We give four further criteria
allowing positive $e$. The general qubit--qutrit inequality remains open.
\end{abstract}
\maketitle

\section{Results}

Let $\trho$ be a density operator on $\C^2\otimes\C^m$, with
finite $m$ and marginals $\alpha,\tau$. Alice makes one of two
rank-one projective measurements with squared overlaps $1/2$.
Code the outcomes by $1,-1$ and call the observables $X,Z$.
Their Bloch axes are perpendicular by the formula for the
overlap of two pure qubit states. Bob uses finite positive
operator valued measures $R$ and $Q$, respectively. For
$(W,N)=(X,R)$ or $(Z,Q)$ write
\[
 p_{si}=\Tr\trho\left(\frac{\id+sW}{2}\otimes N_i\right),
 \qquad
 I_2(W:N)=\sum_{s,i:p_{si}>0}p_{si}\log_2\frac{p_{si}}{p_s p_i},
\]
where $p_s,p_i$ are the marginals of this table. Put
\begin{align*}
 S_2(\omega)&=-\sum_{\lambda_j(\omega)>0}
                 \lambda_j(\omega)\log_2\lambda_j(\omega),\\
 M_2&=I_2(X:R)+I_2(Z:Q),\\
 G_2&=S_2(\alpha)+S_2(\tau)-S_2(\trho)-M_2 .
\end{align*}
All eigenvalues are in decreasing order with multiplicities.
We set $0\log 0=0$ and omit zero-weight terms in ensembles.

The three spectral parameters are
\begin{equation}\label{parameters}
 q=\lambda_2(\alpha),\qquad d=1-\lambda_1(\tau),\qquad
 e=1-\lambda_1(\trho)-\lambda_2(\trho).
\end{equation}
One has $0\le e\le d$. Indeed the projection onto Alice
tensored with a leading eigenvector of $\tau$ has rank two
and expectation $1-d$. The maximum expectation of a rank-two
projection is the sum of the first two eigenvalues, by expanding
in a joint eigenbasis. A pure marginal forces a product state
by positivity, so $q=0$ or $d=0$ gives $G_2=0$.

Write $h_2$ for binary entropy in bits and $\log_2^+ u$ for the
function that equals $\log_2 u$ for $u>1$ and zero on $[0,1]$.

\begin{theorem}\label{main}
For $d>0$ one has
\begin{equation}\label{universal}
 G_2\ge(d-e)\log_2^+(q/d)-d\log_2 6 .
\end{equation}
For every $0<d\le q/2$, $0<q\le1/2$ and $0\le e\le d$ there
is a state on $\C^2\otimes\C^3$ with these parameters for
which, for every choice of the measurements,
\begin{equation}\label{matching}
 G_2\le(d-e)\log_2(q/d)+d\log_2(9\exp(1)/2).
\end{equation}
In addition, every state with $0<d<q$
satisfies
\begin{equation}\label{fixed}
 |G_2-h_2(d)+h_2(e)|\le d\log_2(16\exp(1)/q).
\end{equation}
\end{theorem}

In particular, at fixed $q>0$ and $e/d\to\theta$ as
$d\downarrow0$, the ratio $G_2/(d\log_2(1/d))$ tends to
$1-\theta$. The family in~\eqref{matching} also allows $q$
to vary. Taking $e=0$ and $q/d\to\infty$ shows that the
coefficient one in~\eqref{universal} cannot be increased
with any error bounded by a universal multiple of $d$.

\begin{theorem}\label{positive}
For $d>0$ each row of Table~\ref{ranges} gives a sufficient
condition for $G_2>0$. The two inequalities in a row are
simultaneous and include their endpoints. The last four rows
impose no rank restriction.
\end{theorem}

\begin{table}[ht]
\caption{Sufficient conditions for a strictly positive gap.}
\label{ranges}
\centering
\begin{tabular}{c@{\qquad}c}
\hline
Upper bound on $d$ & Upper bound on $e$\\ \hline
$3q/10$ & $0$\\
$q/5$ & $d/20$\\
$q/6$ & $3d/20$\\
$q/10$ & $2d/5$\\
$q/50$ & $4d/5$\\ \hline
\end{tabular}
\end{table}

\subsection{The qubit--qutrit question}
Schneeloch, Broadbent and Howell~\cite{SBH} proposed $G_2\ge0$
for two locally mutually unbiased pairs of bases. Wang, Wang
and Chen~\cite{WWC} proved the two-qubit case. Zhang and
Qian~\cite{ZQ} obtained counterexamples in every remaining
nontrivial dimension pair except $2\times3$, up to exchange.
Their Theorem VI.1 allows arbitrary finite measurements on
Bob if either qubit readout is uniform. Corollary VII.6 gives
a gap greater than $1/32$ nat for the equal mixture of
$\ket{0,u}$ and $\ket{+,v}$ with orthogonal qutrit records,
where $\ket{+}$ is the positive $X$ eigenvector and $\ket0$
the positive $Z$ eigenvector. The proof in~\cite{mxym} covers
states classical on either party in any basis, including mixed
conditional states. Its five-dimensional discrimination result
is separate.

For local bases with squared overlaps $1/2$ and $1/3$, the
earlier joint spectral bound~\cite{tail} compares $S_2(\tau)$
with a function of $e$. At $e=0$ it applies for
$S_2(\tau)\ge1.370$ bits. Here we address the other end of the
entropy range. The rank condition in~\cite{twin} concerns
$\tau$ itself. A joint state of rank two can have a qutrit
marginal of rank three.

\subsection{Method and conventions}
In proofs use natural logarithms, $L=\log 2$, $G=L G_2$,
$M=L M_2$, $S=L S_2$, $I=L I_2$ and $h=L h_2$. Write
$\KL(\omega\Vert\sigma)=\Tr\omega(\log\omega-\log\sigma)$
when $\operatorname{supp}\omega\subseteq\operatorname{supp}\sigma$,
with the first logarithm evaluated on the support of $\omega$. Terminating decimals in estimates denote exact rationals.

Purify $\trho$ on $ABC$. The leading eigenvector on $B$
selects a vector on $AC$ with mass $1-d$. Its Schmidt space
on $C$ has dimension at most two. On this space we bound both
measurements by a single operator that vanishes on a reference
vector. On the rest of $C$ a weighted information inequality
suffices. The entropy carried by this second part cancels
against a term in $S(B)$. This cancellation makes the constants
independent of $m$.

\section{Binary information and a residual estimate}

For a binary variable of mean $u$ on $\{1,-1\}$ let $d_w(u)$
denote its relative entropy to the binary law of mean $w$,
$|w|<1$. Put
\[
 H(w)=\frac{\at w}{w},\quad H(0)=1,\qquad
 \ell(w)=-\tfrac12\log(1-w^2),\qquad \beta=1-L .
\]
The following estimate is the two-point logarithmic
Sobolev inequality of Diaconis and Saloff-Coste~\cite[Theorem A.2]{DSC}
and Higuchi and Yoshida, as recorded in~\cite[Lemma 2.5]{MS}.
We include a proof to specify the constant.

\begin{lemma}\label{binary}
With $p=(1+w)/2$, $b=1-p$, $a=(1+u)/2$ one has
\[
 d_w(u)\le 2H(w)\left[1-\left(\sqrt{pa}+\sqrt{b(1-a)}\right)^2\right].
\]
\end{lemma}
\begin{proof}
For $0<a<1$ put $t=\sqrt{ab/(p(1-a))}$. Multiply the
difference between right and left by $pt^2+b$, obtaining
\[
 f(t)=2H(w)pb(t-1)^2-pt^2\log t^2+(pt^2+b)\log(pt^2+b).
\]
If $p\ne b$, the function and its derivative vanish at $1$
and $b/p$. Its third derivative
\[
 f'''(t)=\frac{-4pb(b-pt^2)}{t(pt^2+b)^2}
\]
has exactly one zero, simple. Rolle's theorem counting
multiplicities excludes any further zero of $f$ and any higher
multiplicity. Since $f''(1)=4pb(H(w)-1)>0$, the sign is
nonnegative throughout. Use continuity for $p=b$ and for
$a=0,1$.
\end{proof}

Let $E$ be a unit vector on $AC$, let $W$ be a qubit observable
with eigenvalues $1,-1$, and write $w=\ip E{WE}$. We suppress
identity factors. If $|w|<1$ define
\begin{align}
 F_W&=(W-w\id)E,\qquad P_W=F_W F_W^*/(1-w^2),\nn\\
 B_W&=\id-EE^*-P_W,\nn\\
 T_W&=2H(w)P_W+B_W\big((L+\ell(w))\id-wH(w)W\big).\label{tw}
\end{align}

\begin{lemma}\label{observable}
For every state $\omega$ on $AC$,
\begin{align}
 d_w(\Tr\omega W)&\le\Tr\omega T_W,\label{sharpbinary}\\
 d_w(\Tr\omega W)&\le2H(w)(1-\ip E{\omega E}).\label{simplebinary}
\end{align}
\end{lemma}
\begin{proof}
For a unit vector $\xi$, the classical overlap in
Lemma~\ref{binary} is at least $|\ip E\xi|$ by projecting both
vectors onto the two eigenspaces and using Cauchy--Schwarz.
This gives~\eqref{simplebinary}. The plane generated by $E$
and $F_W$ reduces $W$ since $W^2=\id$. On this plane the right
side of~\eqref{simplebinary} is $2H(w)\ip{\xi}{P_W\xi}$.
On its orthogonal complement bound the relative entropy by
the cross entropy $L+\ell(w)-wH(w)\ip\xi{W\xi}$.
Decompose a vector into these two components and use convexity
of $d_w$ on the normalized components with their squared
weights. This proves~\eqref{sharpbinary}. Convexity extends
both bounds to mixed states.
\end{proof}

\subsection{A weighted comparison}

We use a special case of the qubit weight criterion
in~\cite[Theorem 2.1]{hidden}. We give the details since
we need a relative entropy comparison with a reference that
can differ from the mean of an ensemble. Let $\gamma=79/100$.
For a faithful reference $\sigma$ with means $x,z$ and any
qubit state $\omega$ with means $u,v$,
\begin{equation}\label{disk}
 \KL(\omega\Vert\sigma)\ge d_x(u)+\gamma d_z(v).
\end{equation}
The estimate also holds with the two axes exchanged.

To check~\eqref{disk}, write a qubit state as
$(\id+n\cdot\sig)/2$ in a Pauli frame and let $t=|n|^2$.
For $0<t<1$ put $f=H(\sqrt t)$, $a=1/f$ and $D=1-t$.
The Hessian of negative qubit entropy in these coordinates is
$f\id+2f'nn^\top$, by the two eigenvalues $(1\pm\sqrt t)/2$.
Its inverse is $a\id-(a-D)nn^\top/t$ since $f+2tf'=1/D$.
Let $x,z$ now denote the measured coordinates at the point of
evaluation. The two weighted negative binary entropies have
Hessians with their only nonzero entries $1/(1-x^2)$ and
$\gamma/(1-z^2)$ in the corresponding directions. Subtract these Hessians from the qubit Hessian. The
result is positive semidefinite exactly when
\[
 \begin{pmatrix}1-x^2-a&0\\0&1-z^2-\gamma a\end{pmatrix}
 +\frac{a-D}{t}
 \binom{x}{\sqrt\gamma z}\binom{x}{\sqrt\gamma z}^{\!\top}
 \succeq0 .
\]
Indeed for the positive qubit Hessian $J$ and the two
weighted columns $U=(e_X/\sqrt{1-x^2},\sqrt\gamma e_Z/\sqrt{1-z^2})$,
use $J\succeq UU^\top$ if and only if
$U^\top J^{-1}U\preceq\id$, then clear the denominators.

The diagonal entries are nonnegative by $D\le a\le1$.
At fixed $t$ and fixed direction of $(x,z)$ the matrix is
affine in $x^2+z^2$. At zero it is positive semidefinite.
At $x^2+z^2=t$ put $b=x^2/t$. The determinant is
\[
 (1-b)D(1-\gamma)(1-a)
 -b(1-b)t\big((1+\gamma)(a-D)-t\big).
\]
After factoring out $1-b$, test the two endpoints in $b$.
It suffices that
\begin{equation}\label{scalarweight}
 f(1-\gamma(1-t)^2)\ge1-\gamma+2\gamma t .
\end{equation}
Divide the difference by $t$ and expand
$f=\sum_{j\ge0}t^j/(2j+1)$. The constant is $(1-\gamma)/3$.
At $t^{j-1}$, $j\ge2$, the coefficient is
\[
 (1-\gamma)/(2j+1)+2\gamma/(2j-1)-\gamma/(2j-3).
\]
These coefficients are positive for $j\ge3$. Keep terms through
$j=9$ and replace each power for $4\le j\le9$ by its tangent at
$t=12/25$. The resulting quadratic dominates
$.08266t^2-.08609t+.02258$ coefficient by coefficient. The latter
has negative discriminant and positive leading coefficient.
This proves~\eqref{scalarweight}. The origin follows by
continuity. The supporting plane inequality at $\sigma$ for the
resulting convex function gives~\eqref{disk}. Indeed the
derivative of $\Tr\omega\log\omega$ in a traceless direction
$V$ at $\sigma$ is $\Tr V\log\sigma$. Use continuity in the
first state at the boundary.

For a joint state $\zeta$ on $AB$, let
\[
 L_W(\zeta;\sigma)=\sum_i p_i d_w(u_i),
 \qquad w=\Tr\sigma W,\quad u_i=\E_\zeta[W\mid N=i]
\]
with the paired $N$. Expanding the logarithms gives
\begin{equation}\label{splitinfo}
 L_W(\zeta;\sigma)=I(W:N)_\zeta+d_w(\Tr\zeta_A W).
\end{equation}

\begin{proposition}\label{residual}
For all $\zeta$ and all faithful qubit references $\sigma$,
\begin{align}
 I(A:B)_\zeta&\ge I(X:R)_\zeta+\gamma I(Z:Q)_\zeta,\label{weighted}\\
 L_X+L_Z-I(A:B)_\zeta-\KL(\zeta_A\Vert\sigma)&\le .41 .
 \label{budget}
\end{align}
Here $I(A:B)_\zeta=S(\zeta_A)+S(\zeta_B)-S(\zeta)$.
\end{proposition}
\begin{proof}
Use the crossed comparison of~\cite{WWC}. Dephase $A$ in $X$
and apply relative entropy data processing~\cite{Lindblad}
to $\zeta$ and its dephasing under measurement of $Q$.
Relative entropy to a dephasing is the entropy increase, since
the logarithm of the dephased state is block diagonal on its
support. The dephasing dominates half the input, so this also
holds at deficient rank. Rearrangement gives
\[
 I(A:B)\ge I(X:B)+I(A:Q)-I(X:Q).
\]
Here a letter $A$ or $B$ in a mutual information denotes the
unmeasured system.
Apply~\eqref{disk} to the qubit ensemble given $Q$ with its mean
as reference. Averaging gives $I(A:Q)\ge I(X:Q)+\gamma I(Z:Q)$
because the average relative entropy to the mean is the entropy
of the mean less the average entropy. A pure mean gives a
constant ensemble. Now $I(X:B)\ge I(X:R)$ proves~\eqref{weighted}.

Apply~\eqref{disk} also to $\zeta_A,\sigma$ and add to
\eqref{weighted}. Equation~\eqref{splitinfo} gives a bound on
$L_X+\gamma L_Z$. The exchanged estimate bounds
$\gamma L_X+L_Z$. Thus the left side of~\eqref{budget} is at
most $(1-\gamma)\min(L_X,L_Z)$. At least one absolute reference
mean is at most $1/\sqrt2$. In that setting every binary
divergence is at most $\log(4+2\sqrt2)<1.93$, by bounding
cross entropy using the smaller reference probability. This
gives~\eqref{budget}.
\end{proof}

\section{A bound independent of orientation}

We will use a scalar inequality to combine the two operators
in~\eqref{tw}. It removes the direction of the reference Bloch
vector from the bound. Put
\[
 m(w)=H(w)-1+\beta w^2.
\]

\begin{lemma}\label{orientation}
Let $|n|=r<1$, $x=n_X$, $z=n_Z$. For $a=H(r)-\beta$,
\begin{equation}\label{norm}
 m(x)+m(z)+\|a n-xH(x)e_X-zH(z)e_Z\|\le ar .
\end{equation}
\end{lemma}

\begin{proof}
The case $r=0$ is immediate. For fixed $0<r<1$ and
$0\le t\le r^2$ define
\[
 u=H(\sqrt t),\quad k=\frac{u-1}{t}+\beta,\quad
 P(t)=2a(u-rk)-u^2+t k^2 ,
\]
using $k(0)=1/3+\beta$. We show $P(t)>0$. In fact with this
claim, the square of $ar-m(x)-m(z)$ minus the squared norm
in~\eqref{norm} is
\[
 x^2P(x^2)+z^2P(z^2)+2m(x)m(z).
\]
This is positive away from $x=z=0$. Since $ar-m(x)-m(z)$
is positive at the origin, it stays positive by continuity on
the disk $x^2+z^2\le r^2$. This proves~\eqref{norm}.

\emph{Reduction to endpoints.}
Write $c_j=1/(2j+1)$, so $u=\sum_{j\ge0} c_jt^j$. The
coefficient $b_j$ of $u^2$ equals
$(\sum_{i=0}^j c_i)/(j+1)$ by partial fractions.
For $j\ge1$ let $p_j$ denote the coefficient of $P$ at $t^j$.
Expanding $t k^2=(u-1)^2/t+2\beta(u-1)+\beta^2t$ gives
\begin{align*}
 p_j
 &=2a(c_j-rc_{j+1})-b_j+b_{j+1}-2c_{j+1}
       +2\beta c_j+\beta^2\mathbf1_{\{j=1\}},\\
 \frac{p_j}{2c_{j+1}}
 &=a(1-r)+\frac{2H(r)}{2j+1}-L-
   \frac{(2j+3)b_j-1}{2(j+2)}+\frac{5\beta^2}{2}\mathbf1_{\{j=1\}} .
\end{align*}
Here $(j+2)b_{j+1}=(j+1)b_j+c_{j+1}$ and
$c_j/c_{j+1}=1+2/(2j+1)$.

After multiplication by $2j+1$ the second expression is
nonincreasing in $j$. Indeed
\[
 a(1-r)\le 1/(1+r)-\beta(1-r)\le L
\]
by the geometric upper bound on $H$ and convexity of the
middle expression on $[0,1]$. Also $(2j+1)/(j+2)$ increases
and $(2j+3)b_j-1$ is positive and increasing. To see the latter,
write $(2j+3)b_j=(2+1/(j+1))\sum_{i=0}^j c_i$ and bound its
increment below by $(2+1/(j+2))/(2j+3)-1/(j+2)>0$.

Thus the coefficients after the constant term can change sign
only from positive to negative. If the first negative index is
$k_0$, put $t=\lambda r^2$ for $\lambda\in[0,1]$. Comparing
terms on the two sides of that index gives
\[
 P(t)\ge (1-\lambda^{k_0})P(0)+\lambda^{k_0}P(r^2).
\]
All series converge absolutely. If there is no negative index,
$P(t)\ge P(0)$ directly.

\emph{Two polynomial tests.}
Let $b=.307>\beta$. At zero, a lower bound on $P(0)$ is
\[
 A(r)=2\left(\sum_{j=0}^4 c_jr^{2j}-b\right)
        (1-r(1/3+b))-1.
\]
At the other endpoint $u=H(r)$, $r^2 k=H(r)-1+\beta r^2$ and
\[
 r^2P(r^2)=(ra-r^2 k-r\beta)(ra-r^2 k+r\beta).
\]
The smaller factor is $1-(1-r)H(r)-\beta(2r+r^2)$.
Multiply it by $(1+r)/r$ and use
$H(r)\le1+r^2/3+r^4/5+r^6/(7(1-r^2))$. A lower bound is
\[
 B(r)=(1+r)(1-b(2+r))-(1-r^2)(r/3+r^3/5)-r^5/7 .
\]
For a polynomial $\sum_j p_j r^j$ of degree at most $N$, the
Bernstein coefficients are
$\sum_{j=0}^i p_j\binom ij/\binom Nj$ at $i=0,\ldots,N$.
The basis functions $\binom Ni r^i(1-r)^{N-i}$ are nonnegative
and sum to one. For $A$ at degree $11$ and $B$ at degree $5$
the minimum coefficients are respectively
$14312/4640625$ and $53/3500$. Both are positive, as required.
\end{proof}

\section{An operator on the Schmidt support}

Let $\sigma$ be a faithful qubit state with Bloch vector $n$,
$r=|n|$, and let $E$ be a purification on two qubits $AC$.
Write $\sigma_C$ for the other marginal. Define
\begin{equation}\label{Kr}
 K(r)=2L+(1+r)H(r)+(1-r)\beta .
\end{equation}

\begin{proposition}\label{twoqubits}
On the two-qubit space, with $T_W$ from~\eqref{tw},
\begin{equation}\label{operator}
 T_X+T_Z+\log\sigma\otimes\id-\id\otimes\log\sigma_C
 \preceq K(r)(\id-EE^*).
\end{equation}
Moreover, for $q'=(1-r)/2$,
\begin{equation}\label{Kupper}
 K(r)\le\log(1/q')+2-\beta r-r^2/6.
\end{equation}
\end{proposition}

\begin{proof}
Both operators $T_W$ annihilate $E$, as does the difference of logarithms
by Schmidt decomposition. For a unit vector $\xi\perp E$ let
$s$ be its Alice Bloch vector and write
\[
 b=\ip{\xi}{(\id\otimes(2\sigma_C-\id))\xi},
 \qquad h_W=|\ip{\xi}{WE}|^2,\quad W=X,Y,Z .
\]
Here $Y$ is the third Pauli observable. We have
\begin{equation}\label{twirl}
 h_X+h_Y+h_Z=1+b,\qquad b+n\cdot s\le0 .
\end{equation}
For the first equality sum the conjugates of $EE^*$ by the
identity and the three Pauli matrices on $A$. Expansion in
that operator basis gives $2\id\otimes\sigma_C$. For the
inequality take Schmidt coordinates
$E=\sqrt{1-q'}\ket{00}+\sqrt{q'}\ket{11}$. The compression
of $(2\sigma-\id)\otimes\id+\id\otimes(2\sigma_C-\id)$ to
$E^\perp$ vanishes on $\ket{01},\ket{10}$ and has eigenvalue
$-2r^2$ on $\sqrt{q'}\ket{00}-\sqrt{1-q'}\ket{11}$.

Write $H=H(r)$ when there is no argument. Since
$\ip{F_W}{W F_W}=-w(1-w^2)$, expansion of~\eqref{tw} yields
\begin{align*}
 \ip{\xi}{T_W\xi}
 &=L+\ell(w)-wH(w)s_W+\eta(w)h_W,\\
 \eta(w)&=H(w)+\frac{H(w)-L-\ell(w)}{1-w^2}.
\end{align*}
The series for the last numerator gives
\begin{equation}\label{series}
 H(w)-L-\ell(w)=\beta-\sum_{j\ge1}\frac{w^{2j}}{2j(2j+1)}
 \ge\beta(1-w^2)
\end{equation}
because the sum of the coefficients is $1-\log 2$ by the
alternating series. Thus $m(w)-\ell(w)\ge0$.
Using $H(w)\le H$ and $h_W\le1-w^2$ gives
\[
 (\eta(w)-H-\beta)h_W
 \le\frac{m(w)-\ell(w)}{1-w^2}h_W\le m(w)-\ell(w).
\]
The expectation of the logarithmic difference is
$H(n\cdot s-b)$ by diagonalization. Adding and using
\eqref{twirl} bounds the left side of~\eqref{operator} on $\xi$
by
\[
 2L+H+\beta +m(x)+m(z)
 +\big((H-\beta)n-xH(x)e_X-zH(z)e_Z\big)\cdot s .
\]
Since $|s|\le1$, Lemma~\ref{orientation} gives~\eqref{operator}.
Finally $\log(1/q')=L+rH(r)+\ell(r)$. Substitute
\eqref{series} in~\eqref{Kr} to obtain~\eqref{Kupper}.
\end{proof}

\section{Comparing the two spectral tails}

Assume $0<d<q$. Purify $\trho$ on $ABC$, enlarging $C$ if
necessary. Let $\Omega$ be the state on $AC$. By Schmidt
decomposition at $B$,
\begin{equation}\label{AC}
 \Omega=(1-d)E_0E_0^*+\Omega_1,\qquad
 \Omega_1\succeq0,\quad\Tr\Omega_1=d,\quad \Omega_1 E_0=0 .
\end{equation}
The vector $E_0$ is paired with a leading eigenvector of
$\tau$. Let $\sigma_0$ be the marginal on $A$ and $q_0$ its
smaller eigenvalue. Then
\begin{equation}\label{rangeq}
 \frac{q-d}{1-d}\le q_0\le\frac q{1-d}
\end{equation}
since $(1-d)\sigma_0\preceq\alpha\preceq(1-d)\sigma_0+d\id$.
In particular $E_0$ has Schmidt rank two. Let $P$ project onto
its Schmidt support in $C$. Write $\rho_C$ for the original
marginal on $C$ and set $\delta=\Tr(\id-P)\rho_C$.

\begin{lemma}\label{projection}
The two tail weights satisfy
\begin{equation}\label{deltacontrol}
 e\le\delta\le\min\{d,qe/(q-d)\}.
\end{equation}
\end{lemma}
\begin{proof}
The nonzero spectra of $\rho_C$ and $\trho$ coincide. This
gives $e\le\delta$ by maximality of the mass on a leading
plane. Write $\rho_C=N+T$ from the two terms of~\eqref{AC}.
Then $N=PNP\succeq(q-d)P$ by~\eqref{rangeq}, and
$\Tr T=d$, so $\delta\le d$. For a leading rank-two projection
$J$ of $\rho_C$ let
\[
 a=\Tr(\id-J)P=\Tr(\id-P)J,\qquad b=\Tr(\id-J)T .
\]
We have $e\ge(q-d)a+b$. In Hilbert--Schmidt norm, insert
$\id=(\id-J)+J$ to obtain
\begin{align*}
 \sqrt{\delta}&=\|(\id-P)\sqrt T\|_2
 \le \|(\id-J)\sqrt T\|_2+\|(\id-P)J\|_2\|\sqrt T\|\\
 &\le\sqrt b+\sqrt{ad}
 \le\sqrt{b+(q-d)a}\sqrt{1+d/(q-d)} .
\end{align*}
We used operator norm in the factor $\|\sqrt T\|$ and
Cauchy--Schwarz in the last step. This proves the claim, also
for a tied eigenvalue at the cut.
\end{proof}

\begin{proposition}\label{reference}
Let $E$ be any purification of a faithful qubit reference
$\sigma$ on $A\otimes\operatorname{ran}P$. Write $r$ for the
Bloch radius of $\sigma$ and $F_0=(1-d)|\ip E{E_0}|^2$. Then
\begin{equation}\label{master}
 G\ge h(d)-h(\delta)-K(r)(1-\delta-F_0)
            -.41\delta-\KL(\alpha\Vert\sigma).
\end{equation}
\end{proposition}

\begin{proof}
Project the pure state on $ABC$ onto $P$ and $\id-P$ in $C$.
Call the normalized states on the two branches the first and
second states. They have weights $1-\delta$ and $\delta$.
Write $\mu,\eta$ for their $C$ marginals, $\zeta$ for the
second state's $AB$ marginal and $\tau_1$ for its $B$ marginal.
Whenever $\delta=0$, omit the second state and every term with
weight $\delta$. By pinching on $C$,
\begin{equation}\label{pinch}
 S(C)\le h(\delta)+(1-\delta)S(\mu)+\delta S(\eta).
\end{equation}
Indeed the pinching is an average of the identity channel and
conjugation by a reflection. Also $S(\eta)=S(\zeta)$ by purity. The state
$\tau_1$ is supported perpendicular to the leading Bob vector
because the corresponding $E_0$ is supported on $P$. The
compression of $\tau$ off this vector dominates $\delta\tau_1$.
Thus concavity applied to the normalized tail on Bob gives
\begin{equation}\label{Btail}
 S(B)\ge h(d)+\delta S(\tau_1).
\end{equation}

For each setting, Bob's measurement gives an ensemble on $AC$
with mean $\Omega$. For example, an unnormalized member is
obtained by applying $\sqrt{N_i}$ on Bob and tracing out $B$.
Inside this member we may first separate the two $C$ branches
when taking an Alice expectation. Convexity of $d_w$ bounds its
value at the conditional mean by the corresponding mixture.
The projections on $C$ commute with the measurement on $B$.
Consequently, with
$\Omega_P=(\id\otimes P)\Omega(\id\otimes P)$ unnormalized,
\eqref{splitinfo} and~\eqref{sharpbinary} give
\[
 M\le\Tr\Omega_P(T_X+T_Z)
       +\delta\big(L_X(\zeta;\sigma)+L_Z(\zeta;\sigma)\big).
\]
Here the two $T_W$ use $E$ on the first branch. This argument
is valid also for unused columns in either branch.

We bound $S(C)-S(A)+M-S(B)=-G$. Use~\eqref{pinch},
\eqref{Btail} and
\[
 -S(A)=\Tr\alpha\log\sigma+\KL(\alpha\Vert\sigma),\qquad
 S(\mu)\le-\Tr\mu\log\sigma_C ,
\]
where $\sigma_C$ is the marginal of $E$ restricted to $P$.
The contribution of the first branch, including its share of
$\Tr\alpha\log\sigma$, is bounded by the expectation of the
left side of~\eqref{operator} in $\Omega_P$. This is at most
$K(r)(1-\delta-F_0)$ since $\ip E{\Omega_P E}\ge F_0$.
On the second branch the contribution per unit weight is
\begin{align*}
 &L_X(\zeta;\sigma)+L_Z(\zeta;\sigma)
   +S(\zeta)-S(\tau_1)+\Tr\zeta_A\log\sigma\\
 &\qquad=L_X+L_Z-I(A:B)_\zeta-\KL(\zeta_A\Vert\sigma)\le .41
\end{align*}
by Proposition~\ref{residual}. The terms left over are
$h(\delta)-h(d)+\KL(\alpha\Vert\sigma)$. This proves~\eqref{master}.
\end{proof}

\section{Strict gap criteria}

We first choose $E=E_0$ in Proposition~\ref{reference}.
Write $r_0=1-2q_0$, $s=d/q$ and $t=\delta/d$.

\begin{lemma}\label{basic}
For $0<d<q$ one has
\begin{align}
 \frac{G}{d}\ \ge\
 &(1-t)\left(\log\frac{1-s}{s}-1+\beta r_0+r_0^2/6\right)\nn\\
 &\quad +t\log t-.41t-\frac{s}{2(1-s)} .\label{low}
\end{align}
\end{lemma}
\begin{proof}
We have $F_0=1-d$ and
\begin{equation}\label{Dsmall}
 \KL(\alpha\Vert\sigma_0)\le\frac{d^2}{2(q-d)} .
\end{equation}
Indeed $\alpha=(1-d)\sigma_0+d\xi$ for some qubit state $\xi$.
By convexity we can take $\xi$ pure for this upper bound.
Then the squared Bloch length of the mixture is affine in the
component of $\xi$ along the reference axis. Negative entropy
is convex in squared length $u$ since its derivative is
$H(\sqrt u)/2$, nondecreasing by the series. The other term
in relative entropy is affine. Thus the maximum is at an
endpoint, where the matrices commute. This argument also
works at $\sigma_0=\id/2$ with any axis.

Let $p$ be the reference probability at the selected endpoint.
For the probability $(1-v)p+v$ relative to $p$, the binary
divergence and its first derivative vanish at zero. Its second
derivative is
\[
 \frac{1-p}{(1-v)((1-v)p+v)}
 \le\frac{1}{(1-d)q_0}\quad(0\le v\le d).
\]
Integrate twice and use~\eqref{rangeq} to get~\eqref{Dsmall}.
The derivative of $-(1-u)\log(1-u)$ is at least
$1+\log(1-d)$ on $[\delta,d]$, so
\[
 h(d)-h(\delta)\ge
 (d-\delta)\left(1+\log\frac{1-d}d\right)+\delta\log t .
\]
At $t=0$ the last term is zero by continuity. Substitute
in~\eqref{master} and use~\eqref{Kupper} with
$q_0\ge(q-d)/(1-d)$. This gives~\eqref{low}.
\end{proof}

\begin{proof}[Proof of the last four rows of Theorem~\ref{positive}]
By Lemma~\ref{projection}, $t\le(e/d)/(1-s)$. Drop the two
nonnegative radius terms in~\eqref{low}. In each rectangle in
the following table the resulting expression is decreasing in
$s$ and $t$. For $s$ this follows termwise. For $t>0$ the
derivative in $t$ is $\log t+1.59-\log((1-s)/s)$, which is
negative even at the upper right corner. Use continuity at
zero. Substitution gives these strict lower bounds in nats.
\[
\begin{array}{c|c|c|c}
 \text{upper }s&\text{upper }e/d&\text{upper }t&
       \text{lower }G/d\\ \hline
 1/5 &1/20&1/16&.038\\
 1/6 &3/20&9/50&.017\\
 1/10&2/5&4/9&.066\\
 1/50&4/5&40/49&.020
\end{array}
\]
\end{proof}

\subsection{Two references at joint rank two}
Now $e=0$ and hence $\delta=0$. Suppose $s\le3/10$.
If $q<1/20$, then $q_0\le q/(1-d)$ gives $r_0>.89$.
The right side of~\eqref{low} is greater than
\[
 \log(7/3)-1+.306\cdot .89+.89^2/6-3/14>0 .
\]
For larger $q$ we change the reference to the actual qubit
marginal. This removes the relative entropy term and costs
some overlap.

\begin{lemma}\label{overlap}
If $0<d<q$ and $\sigma=\alpha$, a purification $E$ on
$A\otimes\operatorname{ran}P$ can be chosen so that
\begin{equation}\label{fbound}
 F_0\ge(1-q+\sqrt{q(q-d)})^2 .
\end{equation}
\end{lemma}
\begin{proof}
Let $A=(1-d)\sigma_0$. Represent vectors on the two-qubit
space by matrices with the Hilbert--Schmidt inner product.
The two coefficient matrices have the form $\sqrt\alpha U$
and $\sqrt A V$ for $\ket E$ and $\sqrt{1-d}\ket{E_0}$,
respectively, with $U,V$ unitary. A singular value decomposition
of $\sqrt\alpha\sqrt A$ shows that maximizing over $U$ gives
\[
 \max F_0=\|\sqrt\alpha\sqrt A\|_1^2
   =\Tr\alpha A+2\sqrt{\det\alpha\det A}.
\]
The last formula follows by squaring the sum of two singular
values. Write $B=\alpha-A\succeq0$, $\Tr B=d$, and put
$u=\Tr(\alpha B)/d\in[q,1-q]$. Then
\begin{align*}
 \Tr\alpha A&=1-2q(1-q)-du,\\
 \det A&=q(1-q)-d(1-u)+\det B.
\end{align*}
Drop $\det B\ge0$. The remaining determinant bound is positive,
since it is at least $(1-q)(q-d)$. The lower bound on
$\max F_0$ has derivative in $u$ equal to
\[
 d\left(\sqrt{\frac{q(1-q)}{q(1-q)-d(1-u)}}-1\right)\ge0 .
\]
Evaluation at $u=q$ gives~\eqref{fbound}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{positive}]
It remains to treat $q\ge1/20$, $e=0$,
$0<d\le3q/10$. Put $r=1-2q\in[0,.9]$.
By~\eqref{fbound} we have
\[
 \frac{1-F_0}{d}\le
 1+(1-q)\frac{s}{(1+\sqrt{1-s})^2}\le1+.089(1-q).
\]
Using~\eqref{Kupper} and the binary entropy series,
\begin{align*}
 h(d)/d-K(r)&\ge\log(10/3)-1-d/2-\frac{d^2}{6(1-d)}
                +\beta r\\
 &>.123+.381r .
\end{align*}
Indeed the expansion of $-(1-d)\log(1-d)/d$ is
$1-\sum_{j\ge1}d^j/(j(j+1))$. Use $d\le.15(1-r)$,
$\log(10/3)>1.203$ and $\beta>.306$. On the other hand,
\[
 .089(1-q)K(r)
 \le .0445(1+r)(2.694-\log(1-r))<.123+.381r .
\]
For the first inequality use~\eqref{Kupper}. For the strict
one the middle expression is convex, so it suffices to test
$0$ and $.9$, using $\log 10<2.303$. Thus
$h(d)>K(r)(1-F_0)$, proving the claim by~\eqref{master}.
\end{proof}

\section{The logarithmic term}

\begin{proof}[Proof of \eqref{universal}]
We have already treated a pure qubit marginal, so let $q>0$
and put $s=d/q$. First suppose $s\ge2/7$.
By~\eqref{weighted} and its exchanged version,
\[
 G\ge-.21\min(I(X:R),I(Z:Q)).
\]
Decomposition~\eqref{AC} still holds. Even if $E_0$ has a
pure Alice marginal, one of its two absolute means is at most
$1/\sqrt2$. For that observable $W$, take this mean as binary
reference in~\eqref{simplebinary} with $E=E_0$.
Apply the bound to the ensemble given the corresponding Bob
measurement, and subtract the nonnegative divergence at the
mean as in~\eqref{splitinfo}. Since
$\ip{E_0}{\Omega E_0}=1-d$, this gives
$I(W:N)\le2H(1/\sqrt2)d<2.5d$.
As $\log(7/2)+.525<\log6$, this proves~\eqref{universal}
in the stated range.

For $0<s\le2/7$ put $\theta=e/d$, $t=\delta/d$.
By~\eqref{deltacontrol}, $t-\theta\le st$.
Subtracting~\eqref{low} from $(1-\theta)\log(1/s)$ and
dropping the radius terms yields
\begin{align*}
 (1-\theta)\log(1/s)-G/d
 \le{}&(1-t)(1-\log(1-s))+ts\log(1/s)\\
 &+.41t-t\log t+\frac{s}{2(1-s)} .
\end{align*}
The right side is increasing in $s$ on this interval, since
$s\log(1/s)$ increases up to $\exp(-1)$. At $s=2/7$ use
$1.336<1-\log(5/7)<1.337$ and $(2/7)\log(7/2)<.358$.
The result is at most
\[
 1.537+t(-.56-\log t)\le1.537+\exp(-1.56)<\log6
\]
by one-variable maximization, with continuity at $t=0$.
This proves~\eqref{universal} after division by $L$.
\end{proof}

\subsection{A matching family}
\begin{proof}[Proof of \eqref{matching}]
Let $0<d\le q/2$, $q\le1/2$, $0\le e\le d$ and $v=d-e$.
In product coordinates take
\begin{equation}\label{example}
 \rho=(1-q-d)\pr{00}+\pr\psi+e\pr{02},
 \qquad \ket\psi=\sqrt q\ket{10}+\sqrt v\ket{01}.
\end{equation}
The three summands are positive semidefinite and have
orthogonal supports. Their traces $1-q-d,q+v,e$ sum to one
and the first two are at least $e$. The other joint eigenvalues
vanish. The marginal spectra are $(1-q,q)$ and $(1-d,v,e)$
with $1-d$ maximal. Thus the parameters are as claimed, also
at the tie $q=1/2$, $d=e=1/4$.

Write $\phi(u)=-u\log u$ for $u>0$ and $\phi(0)=0$. The
quantum mutual information is
\[
 \phi(q)+\phi(v)-\phi(q+v)
 +\phi(1-q)+\phi(1-d)-\phi(1-q-d).
\]
The last three terms vanish at $d=0$. Their derivative with
respect to $d$ is $\log((1-d)/(1-q-d))\le\log3$, since
$3q+2d\le2$. For $v>0$ the first three terms satisfy
\begin{align*}
 q\log(1+v/q)+v\log((q+v)/v)
 &\le v\log(q/d)+v\big(1+\log(3d/(2v))\big)\\
 &\le v\log(q/d)+d\big(1+\log(3/2)\big).
\end{align*}
The first step uses $q+v\le3q/2$ and $\log(1+v/q)\le v/q$.
For the second, the derivative of the remainder in $v$ is
$\log(3d/(2v))>0$ up to $v=d$. Its value at zero is zero by
continuity. Dropping $M\ge0$ yields~\eqref{matching}.
\end{proof}

\subsection{An error bound uniform in dimension}
\begin{proof}[Proof of \eqref{fixed}]
For $0<d<q$ the inequalities $-e\log e\ge-e\log d$ and
$-(1-d)\log(1-d)\le d$ give
$h(d)-h(e)\le(d-e)\log(1/d)+d$.
Thus~\eqref{universal} gives
\[
 h(d)-h(e)-G\le d(1+\log(6/q)).
\]

For the opposite direction let $\chi$ be the normalized tail
of $\tau$ off its leading ray and $\eta'$ the normalized tail
of $\rho_C$ off its leading plane $J$, of masses $d$ and $e$
respectively. We claim
\begin{equation}\label{commontail}
 d S(\chi)-e S(\eta')\le3dL .
\end{equation}
In the purification project simultaneously onto these two
tail spaces. Let $w$ be the mass and $\chi_*,\eta_*$ the
normalized $B,C$ marginals of this projection. Then
$S(\chi_*)-S(\eta_*)\le L$ by purity and subadditivity since
Alice is a qubit. In the rest of Bob's tail the $C$ space has
dimension two, so the normalized Bob state there has rank at
most four. Trace over $C$ to see that these two parts give
a mixture for $\chi$ of weights $w/d$ and $1-w/d$.
Likewise the common part has weight $w/e$ in $\eta'$ if $e>0$.
The entropy of a mixture is at least the average entropy by
concavity, and at most the average plus the label entropy by
refining the components into their eigenensembles. Indeed the
Gram matrix of the weighted pure vectors has the nonzero
spectrum of the mixture, and pinching it to its diagonal
can only increase entropy. Hence
\[
 d S(\chi)\le dL+w S(\chi_*)+(d-w)2L,\qquad
 e S(\eta')\ge w S(\eta_*).
\]
Subtract to prove~\eqref{commontail}, omitting every term of
zero weight, including the whole $C$ tail when $e=0$.

Since $\rho_C\succeq(q-d)P$, its second eigenvalue is at
least $q-d$. With $p=\lambda_2(\rho_C)/(1-e)\in[q-d,1/2]$,
\begin{align*}
 S(C)&=h(e)+(1-e)h(p)+e S(\eta'),\\
 (1-e)h(p)&\ge h(q)-d(1+\log(1/q)+L).
\end{align*}
Indeed $e\le d$ and
$h(q)-h(q-d)\le\int_{q-d}^q\log(1/u)\,\dd u
 \le d(1+\log(1/q))$, by direct integration.
Use $S(B)=h(d)+d S(\chi)$, $S(A)=h(q)$, $S(AB)=S(C)$,
\eqref{commontail} and $M\ge0$. This gives
\[
 G-h(d)+h(e)\le d(1+\log(1/q)+4L).
\]
Divide by $L$ to obtain~\eqref{fixed}.
\end{proof}

\section{Qubit--qutrit states and the remaining question}

\subsection{Endpoints with exact spectra}
For a check of Theorem~\ref{positive}, use the following state
at the five pairs of endpoints in Table~\ref{ranges}. Take
$q=1/4$, $u=3e/2$, $v=d-e$, $a=1-q-u/2$, $b=q-u/2-v$.
Use the computational bases and the unitary matrices
\[
 \frac{1}{\sqrt2}\begin{pmatrix}1&1\\1&-1\end{pmatrix},
 \qquad
 \frac{1}{\sqrt3}(\exp(2\pi\mathrm i jk/3))_{j,k=0}^2
\]
for the two changes of basis, with columns denoting the new
basis vectors. Orthogonality follows from $1+\omega+\omega^2=0$
for $\omega=\exp(2\pi\mathrm i/3)$, and the entries give squared
overlaps $1/2$ and $1/3$. Write
$f_0=(3,1)^\top/\sqrt{10}$ and $f_1=(-1,3)^\top/\sqrt{10}$.
Put
\begin{equation}\label{tests}
 \ket{\xi}=\sqrt a\ket{f_0,0}+\sqrt v\ket{f_1,1},\qquad
 \rho=\pr{\xi}+b\pr{f_1,0}+\frac{u}{6}\id .
\end{equation}
The vectors $\xi,\ket{f_1,0}$ are orthogonal, $a,b>0$ and
$u,v\ge0$. Thus $\rho$ is positive semidefinite. Its eigenvalues are $a+v+u/6,b+u/6$ and four copies of $u/6$,
with sum one. The two marginal spectra are $(1-q,q)$ and
$(1-d,v+u/3,u/3)$. Thus the prescribed $d,e$ are exact.
The qubit means are $x=3/10$, $z=2/5$.

With outcomes in rows and Bob in columns, the $Z,Q$ table is
\[
 \frac1{10}
 \begin{pmatrix}
 9a+b&v&0\\a+9b&9v&0
 \end{pmatrix}
 +\frac u6\begin{pmatrix}1&1&1\\1&1&1\end{pmatrix}.
\]
The $X,R$ table has entries
\[
 \frac13\left(\frac12+s\left(\frac3{20}
 +\frac45\sqrt{av}\cos(2\pi j/3)\right)\right).
\]
In Table~\ref{examples} the last column is a strict lower
bound with error less than $10^{-9}$ bit. In the first row
both the four zero joint eigenvalues and the unused column
are omitted in the corresponding entropy sums.

\begin{table}[ht]
\caption{Gaps in bits for the states in~\eqref{tests}.}
\label{examples}
\centering
\begin{tabular}{cccc}
\hline
$d$&$e$&Joint rank&Lower bound on $G_2$\\ \hline
$3/40$ & $0$ & 2 & $.371250915$\\
$1/20$ & $1/400$ & 6 & $.257285184$\\
$1/24$ & $1/160$ & 6 & $.198642051$\\
$1/40$ & $1/100$ & 6 & $.094926421$\\
$1/200$ & $1/250$ & 6 & $.009035393$\\ \hline
\end{tabular}
\end{table}

\subsection{Combining the bounds}
Now take $m=3$ and suppose Bob's two measurements are rank-one
projective with squared overlaps $1/3$. The next statement
combines the present bound with earlier results. In particular
it retains a bound in terms of the measured sum when that
sum is small.

\begin{corollary}\label{synthesis}
For $d>0$ put
\[
 B=S_2(\tau)-1.370-h_2(e)
       +\min\{2.85e,\,2.4e+.018,\,.256-e\}.
\]
Then
\begin{align*}
 G_2 &\ge \max\{(d-e)\log_2^+(q/d)-d\log_2 6,\,
                   -381 M_2/11242\},\\
 G_2 &> \max\{-1/300,B\}.
\end{align*}
In particular, at joint rank at most two either $d\le .3q$
or $S_2(\tau)\ge1.370$ suffices for strict positivity.
All qutrit marginals of rank at most two give $G_2\ge0$
independently of the joint rank.
\end{corollary}
\begin{proof}
The first line uses~\eqref{universal} and
\cite[Theorem 1.1]{hidden}, which gives
$I_2(A:B)\ge10861M_2/11242$.
The second follows from~\cite[Theorem 1.2]{biases}
and~\cite[Theorem 1.1]{tail}. Take $e=0$ and use
Table~\ref{ranges} for the strict claim. The last statement
is~\cite[Theorem 1.1]{twin}.
\end{proof}

\subsection{What remains}

If a violation exists, a most negative gap is attained at
a state of rank six with all twelve entries positive
\cite[Theorem 18.1 and Corollary 22.2]{stationary}.
For each table form the operator $L_{WN}$ diagonal in its
product basis with entries $\log(p_{si}/(p_s p_i))$.
At this state, stationarity in every traceless Hermitian
direction gives
\[
 \log\trho=\log(\alpha\otimes\tau)+L_{ZQ}+L_{XR}+G\id .
\]
Indeed differentiation leaves a scalar multiple of the identity,
and tracing against $\trho$ fixes the scalar. The trace of the
exponential of the first three terms on the right would then
be $\exp(-G)>1$. The bounds here leave states outside the
ranges of Table~\ref{ranges} for which the lower estimates are
negative. To settle the sign it would suffice to bound this
trace by one at every remaining stationary state. Each pair
of likelihood operators must come from the same state as the
marginals. The unrestricted comparison and the existence of a
strict counterexample remain undecided.

\subsection{Reproduction}
The ancillary program \texttt{anc/replay.py} uses integer and
rational arithmetic. It checks the polynomial comparisons,
the scalar constants, both endpoint tables and the entropy
intervals. For logarithms reduce by powers of two to
$1\le x\le2$ and set $y=(x-1)/(x+1)$. Then
\[
 0\le\log x-2\sum_{j=0}^{n-1}\frac{y^{2j+1}}{2j+1}
       \le\frac{2y^{2n+1}}{(2n+1)(1-y^2)} .
\]
Use $n=36$ and enclose the square roots by integer square
roots after scaling. To reproduce the checks from the unpacked
source use \texttt{python3 -IB anc/replay.py}. To typeset the
article run \texttt{pdflatex lift.tex} three times.

\end{document}